\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.97in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,graphicx,xcolor,microtype}
\definecolor{ink}{RGB}{22,47,72}
\definecolor{sea}{RGB}{0,111,105}
\raggedright
\usepackage{fancyhdr,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Preventive security and the value of shared charging access},pdfauthor={Justin Candler}}
\begin{document}\thispagestyle{empty}
\color{ink}
{\color{sea}\small NOUS ENTERPRISES LLC \hfill 16 DECEMBER 2026}\par
{\color{sea}\rule{\linewidth}{1pt}}\vspace{0.43in}

{\fontsize{26}{31}\selectfont\bfseries Preventive security and the value of shared charging access\par}
\vspace{12pt}
{\Large Transmission limits, storage and reusable adequacy certificates}\par
\vspace{14pt}
Justin Candler \quad $\cdot$ \quad Version 1.3
\vspace{0.25in}

\textbf{\color{sea}Abstract}\par
How much shortage can a planner overlook by letting batteries charge as if the next outage were known? On a modified 118-bus system, allowing preparation to depend on the outage gives a worst shortage of 5.68 MWh. One common preparation raises the minimum to 39.24 MWh. We derive the least energy needed to satisfy two local import constraints simultaneously. In the two binding examples the shared charging right must be exhausted and the two sites require a unique split. Feasible network schedules attain the bound at base demand and at 10\% growth. Two of 27 comparisons establish a positive gap. In the other 25, overlapping bounds alone do not establish equality.\par
On three test networks, six training solves per network detect 21 of 21 primary violations with topology-specific prices and 19 with prices trained on the intact network. With demand points held fixed, rotating the training states recovers both misses. All six acceptable cases survive. Mixing prices adds no detections. Neither price library identifies the conflict at the two budgets chosen to distinguish common from separate preparation. The import bound identifies both.\par
A separate experiment on daily traces more than doubles simulated 2025 mean unserved energy with storage when outages concentrate on temperature extremes at the same expected event count. This illustrates an exposure assumption. The networks, rights and outage laws are constructed, and the results have no regional reliability interpretation.\par
\vfill
{\small\textbf{\color{sea}Keywords}\quad resource adequacy, preventive security, energy storage, DC power flow, dual certificates}
\clearpage
\section*{1   The decision before the outage}
A planner can promise the same charging capacity twice without noticing it. Suppose one outage leaves an eastern pocket short and another leaves a western pocket short. Under separate optimizations, either battery can draw on all the charging capacity available before the outage. An operator who learns the failed line after charging must divide access between the batteries. Even fully flexible redispatch after the event cannot move energy already stored at the wrong site.\par
Our question is whether a small library of prices can certify that every permissible plan exceeds a shortage budget. An exclusion answers this question in one direction. A surviving query still needs dispatch or a feasible witness. This distinction matters when an application concerns a firm service promise. An ineffective lower bound can cost additional computation. Reusing an invalid bound can reject a viable plan.\par
\subsection*{\color{sea}Three comparisons}
First, we vary the information available when charging. This changes the attainable set of dispatch schedules. Second, we vary the method of finding a lower bound on the same objective. This changes what a screening algorithm can certify. Third, we change exposure to weather in a separate sequential simulation. This changes how often a shortfall occurs. These comparisons have different denominators and cannot be added together.\par
The first two comparisons use the worst total energy shortfall over a specified contingency set. The third uses an expectation over synthetic paths. A rare event can dominate a worst-case objective while adding little to an expectation. Conversely, recurring moderate shortages can dominate expected energy. A planner needs a criterion before a threshold has a useful meaning.\par
\subsection*{\color{sea}Scope}
The networks are linear test systems with imposed limits. Generation and storage can respond freely within their block constraints. We do not model voltage feasibility, frequency response, unit starts, repair times or procurement costs. The study establishes neither a regional capacity credit nor compliance with a planning criterion. Its testable claim is narrower. Under a fixed shared right, preparation can determine the binding shortage even if every single-event optimization meets a proposed budget.\par
\clearpage
\section*{2   What earlier comparisons establish}
The experiments evolved as each test exposed a different failure mode. Table 1 gives the relevant counts. A case denotes a query within its own design. The same underlying operating models recur, so the counts cannot be pooled into an independent sample.\par
\subsection*{\color{sea}Table 1   What each experiment resolved}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}\toprule
Study & Comparison & Observed result\\\midrule
I & Import cuts, 48-hour operation & 12 of 21 violations detected\\
II & Electrical recovery on the same cases & 21 of 21 detected\\
II & Additional load increments & 95 of 95 versus 49 of 95\\
III & Cached versus retained basis & 17 of 18 wins on dense grid\\
IV & Updated limits & 89 of 98, zero false exclusions\\
V & Intact plus local outage prices & 307 of 385 detected\\
VI & Matched fit counts, local prices & 21 of 21 preventive violations\\
\bottomrule\end{tabular*}}\par
The initial storage comparison reversed the ranking of two sites after restricting imports at bus 7. The elementary cut missed nine exclusions. Adding electrical constraints recovered all nine. The additional 192 queries in Study II changed load increments on the same model families. They test interpolation and extrapolation within those families. They offer limited evidence about new networks.\par
The retained-basis experiment provides a demanding timing comparison. A retained simplex basis already exploited nearby queries. Cached screening saved a median 4.92\% in paired trials on 72 queries, with an interquartile range from a 19.31\% loss to a 17.16\% saving. On 192 queries the median saving was 18.97\%. Fitting fresh prices lost all 36 paired comparisons. Reuse volume belongs in any cost argument.\par
Changing ratings and charging access in the transfer experiment produced 23 false exclusions among 94 acceptable cases with stale bounds. Recalculation removed all 23. The contingency study then changed topology. Transferred prices detected 156 of 385 violations, event-specific prices detected 281, and their union detected 307. The union spent more fits. The present experiment equalizes training solve counts and introduces a common preparation decision.\par
Source for Table 1 and the preceding comparisons is the archived experiments in Nous Enterprises LLC (2026a, 2026b). Each count is conditional on its recorded threshold.\par
\clearpage
\section*{3   A common preparation problem}
Let $u$ describe generation, power flows, charging, spillage and unmet load before the outage. A state $s$ has feasible pairs $(u,v_s)\in F_s$ with recourse $v_s$. The two blocks have unserved energies $a(u)$ and $b_s(v_s)$ in MWh. Separate optimization and common preparation give
\begin{align*}
 R&=\max_s\min_{(u,v_s)\in F_s}\{a(u)+b_s(v_s)\},\\
 J&=\min_{u,(v_s)}\{a(u)+\max_s b_s(v_s)\}\quad
      \text{subject to }(u,v_s)\in F_s\quad\forall s .
\end{align*}
The states comprise an intact network and each of two single outages. Only the second block can adapt to the state in the common problem.
\subsection*{\color{sea}Proposition 1   When the decision changes}
For a nonempty finite state set with attained finite minima, let
\[
 U_s(B)=\{u:\exists v_s,\ (u,v_s)\in F_s,\ a(u)+b_s(v_s)\le B\}.
\]
Then $R\le J$. Equality holds exactly when $\bigcap_s U_s(R)$ is nonempty. Separate optimization accepts and common preparation rejects precisely for budgets $B\in[R,J)$.
\par
\textit{Proof.} The condition $R\le B$ means that every $U_s(B)$ is nonempty. The condition $J\le B$ means that their intersection is nonempty. The second implies the first. Apply these equivalences at $J$, at $R$ and then at an arbitrary budget. The linear test models have bounded variables and permit shedding all load, so the assumed minima exist.\hfill$\square$\par
\subsection*{\color{sea}Interpretation of the time blocks}
Both blocks last four hours. First-block positive load is 60\% of base. The initially empty batteries charge at powers $q_i$ bounded by 60\% of their local base demands $D_i$. Together they draw at most $C=0.45\min(D_1,D_2)$ MW. Each stores 3.6 $q_i$ MWh after losses. Second-block output can use at most 0.9 $q_i$ MW over four hours. Unused energy receives no terminal credit.\par
The peak adds $x$ times base demand at each selected site. Other positive demands return to base. The common program minimizes pre-event shedding plus an epigraph variable covering each four-hour recourse shortage. Outage identity is revealed between blocks. No restriction forces common post-event generation. This isolates the effect of shared preparation from slower corrective controls.\par
\clearpage
\section*{4   Transfer on a meshed network}
An electrical flow must satisfy conservation and admit consistent bus angles. In an oriented network let $d_e$ equal signed reactance times the tap ratio times flow, in a common per-unit scaling. With zero phase shifts the corresponding angle difference is $d_e$. Fix a spanning tree and recover potentials by adding the signed drops along its unique paths from a reference. Each chord then needs one additional equality.\par
\subsection*{\color{sea}Proposition 2   Retained chords}
Given potentials satisfying all tree edges, a retained chord is consistent exactly when its drop equals the signed path sum between its endpoints. Necessity follows by telescoping along the path. Conversely, imposing that equality for every surviving chord extends the tree potentials to every live edge. Removing a chord requires its flow to vanish and its cycle equality to disappear. Keeping the old equality would incorrectly equate the terminal angles of an open line.\par
The construction permits overlapping cycles and any number of chord removals with the tree retained. It gives no automatic transfer rule for a failed tree edge. One must select a surviving tree or treat connected components separately and rebuild the affected equations. The experiment selects two removable edges together, then opens one at a time.\par
\subsection*{\color{sea}Table 2   Deterministic network selection}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}\toprule
Case & Buses / lines & Cycle rank & Storage buses & Outage alternatives\\\midrule
IEEE 30 & 30 / 41 & 12 & 7, 21 & 5-7 or 10-21\\
118 & 118 / 186 & 69 & 60, 78 & 59-60 or 77-78\\
300 & 300 / 411 & 112 & 192, 120 & 191-192 or 116-120\\
\bottomrule\end{tabular*}}\par
We take the two largest positive loads without online generation meeting the removal rule, using file order to break ties. Each incident line receives 1.15 times local demand divided by degree, with the smaller limit on a shared line. Other lines receive one third of total positive demand. The source rating fields used here are zero. These constructed bottlenecks make the comparison reproducible and particularly favorable to local import arguments.\par
Online units range from zero to maximum output. Zero taps mean unity. Negative loads become optional injections up to their magnitude. Case 300 retains eight negative loads and a negative reactance. Input identities follow MATPOWER (2026) and grid.py. Each primal witness is checked against reconstructed angle differences.\par
\clearpage
\section*{5   Recomputing and mixing price bounds}
Write the dispatch problem in equality form with finite variable bounds. Let $A$ be the equality matrix, $b$ the right-hand side, $c$ the cost vector and $[\ell,h]$ the variable box. For any equality prices $y$ define residuals $r$ and a lower bound $L$ by\par
\[r=c-A^\top y\]
\[L(y)=b^\top y+\sum_j\min\{\ell_j r_j,h_j r_j\}\]
For a feasible vector $z$, substitute $Az=b$ into the objective. The residual term in each coordinate is at least its minimum on the interval, so $L(y)$ is at most the cost of $z$. This derivation needs no assumption of price optimality. An intact price can be transported by aligning rows and recomputing all residuals in the target system. New equality rows can receive price zero. The old numerical value has no such guarantee.\par
\subsection*{\color{sea}Proposition 3   The lift from combining prices}
Let $m(t)=\min(0,t)$. Mix two aligned prices with weights $1-w$ and $w$ in the unit interval. For residuals $a$ and $b$ at one coordinate, the gain over the weighted endpoint values is\par
\[(h-\ell)\,[m((1-w)a+wb)-(1-w)m(a)-w\,m(b)]\]
This is nonnegative because $m$ is concave. It vanishes if the residuals have the same weak sign. A positive gain over a weighted average need not beat the larger endpoint. Further, a pair that beats its endpoints can still lie below a third price. Our evaluation compares full maxima, preserving all original prices.\par
This is a direct implementation of the pairwise multiplier idea in ReCALL (Rafiei \& Chevalier, 2026, Section IV.C, equations 20-23 and Algorithm 2) for our equality and box formulation. We use weights 1/4, 1/2 and 3/4. The upper bound on local shedding varies with demand. Accordingly we add the gain times the changing box width to the slope as well as updating the intercept. A fixed lift would omit part of the response.\par
We embed a two-block price by keeping its first-block rows, placing the event rows in one recourse block and filling the others with zeros. The final winning price is evaluated directly against the full target matrix at each query. This guards against errors in the accelerated affine evaluation. The comparison covers a specific mixing operation. It does not reproduce the complete ReCALL pipeline or its published test systems.\par
\clearpage
\section*{6   Equal training budgets}
A library can spend its next optimization on locating the intact threshold more precisely or on sampling a new outage. We allow six two-block fits per network for either strategy. The adaptive arm bisects a 0 to 100 percent integer interval and fits one quarter percentage point below each integer midpoint, floored at zero. Its decision uses the primary budget. The local arm fits 15 and 65 percent on each of three topologies. All recorded training percentages are distinct from the nine test percentages on each network. Training and testing share the networks, outage choices and stress direction.\par
The nine queries run from zero through 80\% additional local demand in ten percentage point steps. The primary budget is four hours times 25\% of the two sites' combined base MW. The screen rejects only if a lower bound strictly exceeds the budget. The control uses rational bounds on common dispatch. All 27 intervals resolve the decision at each of the three thresholds.\par
\subsection*{\color{sea}Table 3   Primary exclusions by network}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llllll@{}}\toprule
Case & Budget MWh & Violations / 9 & Adaptive & Local & Acceptable\\\midrule
IEEE 30 & 40.3 & 8 & 8 & 8 & 1\\
118 & 149 & 6 & 4 & 6 & 3\\
300 & 1,577 & 7 & 7 & 7 & 2\\
Total & Varies & 21 & 19 & 21 & 6\\
\bottomrule\end{tabular*}}\par
\subsection*{\color{sea}Table 4   Threshold sensitivity across 27 queries}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}\toprule
Budget ratio & Violations & Adaptive & Local & False exclusions\\\midrule
0.10 & 26 & 23 & 26 & 0\\
0.25 & 21 & 19 & 21 & 0\\
0.50 & 14 & 11 & 14 & 0\\
\bottomrule\end{tabular*}}\par
The local strategy is preferable for this particular query stream if fitting costs are comparable. The additional detections occur at 30\% and 40\% growth on the 118-bus network. The sensitivity rows reuse the same costs, training libraries and load points. They do not represent 81 independent trials. A policy that selected the two outages after seeing the test results would need a new evaluation.\par
The separate and preventive decisions agree throughout the primary panel. Perfect recall at this threshold therefore supplies little evidence that a library understands a conflict between preparations. Section 8 examines the costs directly. Results are keyed by case and percent in results.json, with exact thresholds in benchmark.py.\par
\clearpage
\section*{7   The computational comparison}
An equal count of optimizations does not equalize total work. The adaptive arm maps six prices to each of three states, producing 18 endpoints. Adding three interior weights for every unordered pair gives 477 candidates. Six local endpoints give 51 candidates under the same rule. Pair construction, exact arithmetic and lookups incur different costs.\par
\subsection*{\color{sea}Table 5   Median milliseconds per nine-query sweep}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}\toprule
Network & Adaptive & Adaptive mixed & Local & Local mixed\\\midrule
IEEE 30 & 0.221 & 20.552 & 0.281 & 3.000\\
118 & 0.206 & 16.276 & 0.071 & 2.223\\
300 & 0.211 & 13.318 & 0.074 & 1.488\\
\bottomrule\end{tabular*}}\par
Each entry is the median of 11 sweeps using stored affine functions and rational arithmetic. The archived timing record in original-timing.json includes library construction separately. The measurements exclude training solves, witness recovery and fallback dispatch. They are descriptive of a shared machine. One short run cannot resolve small timing differences between networks.\par
\subsection*{\color{sea}What the extra computation bought}
The original price mixtures produced no increase. A fresh reconstruction improved the adaptive bound at all nine 118-bus points by at most $7.75\times10^{-10}$ MWh. No decision changed. Adjusting just the common charging price in the original diagnostic likewise produced no additional detections. With other prices fixed, the minimum of zero and the two unpriced charging residuals gives a valid supporting price for the pooled constraint. Repricing cannot recover information absent from the remaining coefficients.\par
A local workflow would request 18 training solves and six full dispatches. The adaptive workflow would request 18 and eight. Direct evaluation would request 27 full dispatches. The training programs each contain one recourse block. A full dispatch contains three. Neither raw solve counts nor online timing establish an end-to-end speed advantage over a retained basis. The retained-basis results in Section 2 leave that question open.\par
The strongest alternative explanation is that these paths traverse too few price regimes. For example, changing a single scalar demand increment can leave the same active limits binding over many adjacent points. A harder test would move demands independently, vary access at fixed demand, and use a disjoint topology set. A gain under those conditions would limit the present negative result to these paths.\par
\clearpage
\section*{8   A discrepancy hidden by the budget}
At zero extra load on the 118-bus system, either individual outage appears manageable if the operator knows the event in advance. One common plan loses another 33.56 MWh. At 10\% extra load the gap narrows to approximately 4.27 MWh. The other 25 paired intervals overlap. Overlap leaves exact equality undecided unless certified separately.\par
\subsection*{\color{sea}Table 6   The two separated cases in MWh}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llllll@{}}\toprule
Added load & Separate R & Common J & Local bound & Midpoint & Import bound\\\midrule
0\% & 5.6800 & 39.2400 & 5.1656 & 22.4600 & 39.2400\\
10\% & 64.7656 & 69.0400 & 64.7656 & 66.9028 & 69.0400\\
\bottomrule\end{tabular*}}\par
Both values of J are exact. The midpoints use the separate upper and common lower endpoints before rounding. They diagnose the difference once observed. Neither library excludes at these budgets, with or without mixing. A budget of 20 MWh at zero load growth gives another example. Every separate problem admits a compliant plan, yet no common plan qualifies.\par
\subsection*{\color{sea}What the two outages require}
At each site $i$ let $I_i$ be the sum of surviving incident line ratings under its designated outage. There is no local generator. A four-hour demand $d_i$ and first-block charge $q_i$ imply worst total shortage $W\ge4(d_i-I_i-0.9q_i)$. Flow conservation caps imports at $I_i$, battery output is at most $0.9q_i$ MW, and shedding elsewhere is nonnegative. The same two charges must satisfy both events.\par
\begin{center}
\begin{tikzpicture}[x=.142cm,y=1cm,font=\small]
\foreach \x in {0,10,20,30,40,50,60,70}{\draw[black!14] (\x,0)--(\x,1.78);\node[below] at (\x,0){\x};}
\foreach \y/\a/\b/\name in {1.35/5.68/39.24/Base,0.5/64.765595/69.04/{+10\%}}{
\node[anchor=east] at (-1,\y){\name};
\draw[sea,line width=3pt] (\a,\y)--(\b,\y);
\fill[ink] (\a,\y) circle (2.6pt);
\draw[sea,fill=white,thick] (\b,\y) circle (2.6pt);}
\node[below] at (35,-.42){Shortage budget (MWh)};
\end{tikzpicture}\par
\small Budgets where the two preparation rules disagree. The filled endpoint is included. The open endpoint is excluded. The 10\% lower endpoint is plotted to display precision.
\end{center}
The primary 149 MWh budget lies beyond both segments. Evaluating only this budget would conceal both differences. At 10\% growth the separate optimum lies between 64.76559458 and 64.76559467 MWh. Its final digits remain unresolved.\par
\clearpage
\section*{8.1   How to divide a shared charging right}
Write $A_i=4(d_i-I_i)$ for the local energy deficit before discharge, $u_i=3.6q_i$ for available discharge energy and $E=3.6C$ for the shared energy allowance. All three are in MWh. Retain only $u_i\ge0$, $u_1+u_2\le E$, $W\ge0$ and $W\ge A_i-u_i$ for $i=1,2$. This relaxation omits upstream bottlenecks and individual equipment limits.
\subsection*{\color{sea}Proposition 4   Exact cost of the two-site relaxation}
For $E\ge0$ and budget $B\ge0$ a split exists exactly when
\[
 (A_1-B)_+ + (A_2-B)_+\le E,\qquad z_+=\max(0,z).
\]
Consequently the least attainable relaxed shortage is
\[
 H=\max\{0, A_1-E,A_2-E,(A_1+A_2-E)/2\}.
\]
\textit{Proof.} Each site requires at least $(A_i-B)_+$, and allocating exactly those amounts suffices. Expand their sum into the maximum of zero, either single deficit less $B$, and the sum of deficits less $2B$. Solving the four inequalities gives $H$. Every feasible network plan satisfies the retained constraints, hence $J\ge H$. If $2H=A_1+A_2-E$, the two lower bounds on $u_i$ sum to $E$. Any attaining split must use all the energy and satisfy $u_i=A_i-H$.\hfill$\square$\par
\subsection*{\color{sea}A binding pair at buses 60 and 78}
The demands are 78 and 71 MW. The surviving import limits are 59.8 and 40.825 MW. The charging right is 31.95 MW, giving $E=115.02$ MWh. At base demand the deficits are 72.8 and 120.7 MWh. The shared term gives $(193.5-115.02)/2=39.24$ MWh. The unique charges are $839/90$ and $4073/180$ MW. At 10\% growth the bound rises to 69.04 MWh and the charges become $437/45$ and $4003/180$ MW. Feasible rational network schedules attain both bounds. A separate angle formulation returned the same costs to numerical precision, with maximum violation below $6\times10^{-11}$ in its scaled equations.\par
Across 27 queries this retrospective bound detects 15 of the 21 primary violations. It improves on the local price bound only in the two cases above, where it also rejects both diagnostic midpoint budgets. It adds no primary detections. A planner can use this inexpensive calculation to identify a charging conflict. A passing result still requires a feasible network schedule.\par
\clearpage
\section*{9   A chronological exposure experiment}
The network tests ask what can happen during a specified outage. To examine how often shortages occur, we use a separate synthetic import pocket. It has no correspondence to a particular bus in Table 2. The experiment preserves daily co-movement in regional demand, two-station temperature and reported nuclear outages while varying the exposure of one hypothetical link.\par
\subsection*{\color{sea}Observations and transformations}
We use EIA-930 PJM hourly demand to form daily maxima in local operating time. Each peak of 140 GW corresponds to 100 MW of pocket load. Hourly fractions come from 169 complete local days in the separate project load record. We divide each day by its maximum, average by hour, then rescale to unit peak. Every modeled day has 24 hours. This suppresses day-specific peaks within the day and uses a 2025 shape even for the retrospective comparison.\par
Available imports before the link event are 108 MW less 25 MW times the share of capacity reported out at four Pennsylvania nuclear facilities. This coefficient is imposed. The link loses 30 MW from hour 16 through hour 21 on an event day. Daily event probability is 1.5\% plus 5.5 percentage points when the two-station midpoint is at most 32 F or at least 80 F. We compare this with a constant probability of identical calendar mean and a doubled conditional probability.\par
The battery begins empty, holds 80 MWh of deliverable energy and discharges up to 20 MW against shortage. It charges from available headroom before 16:00 with either 5 or 20 MW of access and 90\% net efficiency. We carry energy between dates. A reset control discards inventory each midnight. No strategy anticipates the next event.\par
\subsection*{\color{sea}Probability accounting}
Each year uses 2,000 common uniform paths generated by PCG64 with seed 140000 plus year. Conditional on the fixed trace, days are independent. With no storage, expected losses are the sum of daily costs weighted by event and no-event probabilities. With stock carry the entering inventory depends on earlier events. We estimate the expectation path by path and use the sample deviation of paired differences divided by the square root of 2,000 for simulation error.\par
The trace contains 77 extreme days in 2025 and 48 among the included dates in 2024. We do not infer failure rates from these counts. Perkin et al. (2017) illustrate the fault history needed to estimate weather dependence.\par
\clearpage
\section*{10   Risk depends on when outages occur}
Holding expected outage days fixed, the temperature rule raises 2025 simulated mean shortage with full charging access by 82.84 MWh, with paired standard error 1.85 MWh. This comparison isolates the time allocation of a hypothetical risk on a fixed demand and availability trace. The uncertainty in the assumed hazard is much larger than the precision of the simulation can establish.\par
\subsection*{\color{sea}Table 7   Modeled shortage over each included record}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllllll@{}}\toprule
Year / hazard & No store & 20 MW & SE & 95th pct. & P(>100) & Loss h\\\midrule
2025 constant & 361.15 & 65.11 & 1.49 & 194.57 & 25.50\% & 5.60\\
2025 weather & 588.71 & 147.95 & 2.31 & 342.93 & 63.20\% & 12.30\\
2025 doubled & 1082.87 & 298.17 & 3.20 & 552.81 & 93.10\% & 24.69\\
2024 constant & 192.31 & 36.82 & 1.07 & 134.42 & 11.35\% & 3.31\\
2024 weather & 368.46 & 104.77 & 1.81 & 253.31 & 46.60\% & 9.10\\
2024 doubled & 722.40 & 214.65 & 2.46 & 402.18 & 84.95\% & 18.66\\
\bottomrule\end{tabular*}}\par
The no-storage column is the analytically weighted expectation in MWh. Remaining columns describe simulated full-access results, including the standard error of the mean, 95th percentile, fraction of paths exceeding 100 MWh and mean hours with shortage. Subtracting simulated mean losses from an analytic control gives a different estimator from a paired simulation. The paired 2025 weather saving relative to simulated no storage is 441.14 MWh with standard error 3.38.\par
\subsection*{\color{sea}Charging access and inventory}
Moving from 5 to 20 MW of charging access saves 3.96 MWh on the 2025 weather paths, with paired error 0.19. Keeping energy overnight instead of discarding it saves 1.60 MWh with error 0.09. Under doubled probabilities those two savings become 11.20 and 2.90 MWh. In 2024 the baseline gains are 0.75 and zero. The zero result concerns this policy and these paths.\par
These are conditional energy totals, with no annual scaling. A hazard tied to different hours, longer outages, a different shape, imperfect availability or serially correlated failures could change both the magnitude and ordering. Source fields are weather.json, year, hazard, weighted\_no\_storage, full, carry and access.\par
\clearpage
\section*{11   What the evidence supports}
The central result is a difference in the order of decisions. Certifying each event after allowing preparation to change can conceal a conflict in a scarce shared resource. On the 118-bus example the conflict is measurable and a two-term bound explains it completely. The certificate becomes useful because it retains the shared charging variables until both event inequalities have been combined.\par
\subsection*{\color{sea}Competing explanations}
The original strategies changed both the demand points and the network states used for fitting. Annex C holds the six points fixed within each comparison. Training only on the intact state gives 19 detections for either placement. Each of three rotations through the intact state and the two outages gives 21 for either placement. Thus moving the points alone did not recover the two misses. Alternative optimal prices can still give different bounds away from their training points. This comparison reuses the original queries.\par
The import bound has a complementary weakness. It ignores restrictions upstream of the incident lines. In the other two networks and at higher loads it can leave considerable shortage unexplained. A future test should freeze the site-pair rule and compare coverage on new contingencies against intact and local fits at identical demand locations. It should include islanding, variation in useful charging hours and a retained-basis timing control with all preprocessing charged.\par
\subsection*{\color{sea}Relationship to prior work}
Corrective controls involving storage and dynamic line limits have been studied in security-constrained power flow (Zeng et al., 2024). Reusable multiplier bounds and their mixtures also have direct precedent (Rafiei \& Chevalier, 2026). The contribution here is the matched comparison, the recorded failures and a reproducible illustration of a shared charging conflict. We make no priority claim for weak duality, the information relaxation, cycle consistency or convex mixing.\par
\subsection*{\color{sea}Decision implication}
For repeated screening under these constructed limits, start with topology-specific prices. Where the same charging allowance supports several contingencies, retain the shared decision in a joint dispatch or derive a valid bound that couples the events. Send every surviving query to dispatch when an affirmative answer is required. Any operational use would require independent review of the contingency set, enforceable charging limits, real thermal ratings, response constraints and the reliability criterion.\par
\clearpage
\section*{Annex A   Verification and model boundaries}
\subsection*{\color{sea}Numerical evidence}
The network design was committed before evaluation at cc9c9ef6abe6e5dac5abf5cfb4613e5c74af129b. The chronology design and repricing diagnostic followed the initial network evaluation at aaebf092e57809d12e35d471b029fd332e393c9f. The paired import argument followed both. We retain the earlier negative results.\par
SciPy's HiGHS dual simplex produced candidate solutions. Sparse integer elimination recovered rational primal schedules and the equality prices were rounded to multiples of one trillionth. Exact box minimization bounds each optimum below. Exact equality, box and angle checks establish the feasible upper bound. The archive contains 36 training, 81 separate and 27 common pairs of witnesses. The largest common interval width is below 0.000000103 MWh. Only matching rational endpoints warrant an exact optimum claim.\par
\subsection*{\color{sea}Table 8   Scope of the mathematical checks}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrp{8.3cm}@{}}\toprule
Argument & Results & Assumptions or conclusion\\\midrule
Cycles and chords & 4 & Consistent paths and potentials are supplied.\\
Price combinations & 4 & Scalar mixing inequalities and validity in the target model.\\
Shared decisions & 3 & Exclusion, restriction and a strict example.\\
Import bounds & 4 & Conditional inequalities and the base 118-bus calculation.\\
Preparation & 8 & Attained thresholds, the two-site optimum, equality conditions and both charging splits.\\
\bottomrule\end{tabular*}}\par
The verification uses rational arithmetic. Proposition 1 assumes the two budget tests characterize the attained objectives. Proposition 4 establishes the exact optimum of the two-site relaxation. Its application to the network requires the nodal inequalities. An exact feasible dispatch then supplies the upper bound. The proofs establish uniqueness of the two charging quantities in the binding cases. Other dispatch quantities may vary.\par
The Lean 4.36.0 package checks 23 declarations concerning these arguments along with 91 earlier supporting results. Six checker configurations accepted the final export. The replication archive (\href{https://doi.org/10.5281/zenodo.25310771}{10.5281/zenodo.25310771}) records the earlier interrupted checker runs, the revised proof of the same arithmetic and the shared dependencies. Network parsing, matrix assembly, solver implementation, simulation and physical interpretation remain separate checks.\par
The regenerated schedules differ in 20 of 27 rows of separate preparations and one row of common preparations. The costs and import bounds in all 27 rows agree exactly with the earlier diagnostic. Neither of the two binding common charge pairs changed.\par
\clearpage
\section*{Annex B   Input audit and uncertainty}
\subsection*{\color{sea}Network records}
The case files are case\_ieee30.m, case118.m and case300.m from MATPOWER revision a3a6d8241ef594244c93c14ea49e825c171c2e1b. Bus columns 1 and 3 give identifier and active MW. Generator columns 1, 8 and 9 give bus, status and maximum MW. Branch columns 1, 2, 4, 6, 9, 10 and 11 give endpoints, reactance, rate A, tap, shift and status. Row order breaks ties. The model verifies unique bus keys and valid generator and branch endpoints. Zero ratings have no empirical interpretation in this study.\par
\subsection*{\color{sea}Regional records}
The project file pjm\_load\_act\_hr\_2025.csv has a header on row 4 and 4,079 consecutive valid hours in rows 5-4083. Columns A, B, D and F supply UTC ending time, local start, operating date and MW. The 23-hour March 9 is excluded from the 24-hour shape. We did not splice its levels into the public demand series.\par
EIA-930 respondent PJM, type D, uses hourly MWh divided by one hour. The UTC hour ending minus one hour gives the start converted to New York local time. Demand is complete for 8,760 hours in 2025. The earlier record lacks 22 of 8,784 values. We exclude March 10, 2024 and restart inventory at zero after the gap. Each record retains 365 dates matched to weather and reported outages.\par
NOAA Daily Summaries stations USW00094823 and USW00013739 supply daily highs and lows in Fahrenheit. The midpoint is their four-value average. The source audit found no missing extrema. EIA nuclear facility keys 6040, 6105, 3166 and 6103 supply summed daily outage and capacity MW. All 1,460 and 1,464 facility-date keys are present. The API reported twice as many results as distinct keys. That discrepancy remains unresolved. We use the unique keys once as a scenario input and draw no conclusion about forced outage rates.\par
The source inventory, aggregation code and dated completeness audit are in campaign\_b13/sources.json, regional.py and REGIONAL.md. The conditional simulation uses the retained public summaries and a fixed profile. Updated agency data would constitute a new experiment. Sampling errors exclude measurement, model, policy and parameter uncertainty.\par
\clearpage
\section*{Annex C   Separating training location from topology}
The original comparison changed both the locations of the training points and the network states used in fitting. To examine these effects separately we repeated the comparison on the same three systems with fixed training locations inside each comparison. This additional test was designed after inspecting the two missed detections. It tests their sensitivity to placement on these paths.\par
\subsection*{\color{sea}Design}
Each strategy solves six training problems per network. The first set of six demand increments reuses the original intact bisection points, in their original order. The second uses 5, 15, 25, 55, 65 and 75 percent in ascending order. Neither set intersects the nine test increments on its own network. Within each set, one strategy trains only on intact conditions. The other assigns successive points cyclically to the intact state and the two single outages, with each of the three possible starting states.\par
Each fit is transferred to all three target states by recomputing its lower bound. This gives 18 candidates for every strategy. We omit mixtures in this comparison. Each new training schedule is checked for feasibility and angle consistency. Each candidate is evaluated on the full common problem. The classification uses the original budget and checked objective intervals. The six intact bisection locations are treated as given in the comparison. Selecting those locations from scratch would require extra work for the rotating strategies.\par
\subsection*{\color{sea}Table 9   Primary detections on the original 27 queries}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrrr@{}}\toprule
Locations & Fitted states & 30 buses & 118 buses & 300 buses & All\\\midrule
Bisection & Intact &8&4&7&19\\
Bisection & Each rotation &8&6&7&21\\
Fixed & Intact &8&4&7&19\\
Fixed & Each rotation &8&6&7&21\\\bottomrule
\end{tabular*}}\par
Each rotation produced the displayed counts individually. The six acceptable queries survived every screen. At 30\% and 40\% demand growth on the 118-bus case, changing the fitted states recovered both missed violations under each tested placement. No library excluded either of the two diagnostic midpoints.\par
\subsection*{\color{sea}Interpretation}
The original result survives these changes to sampling location. Training on the outage states mattered for these two decisions. The common charging conflict remains unresolved by the price libraries. These repeated queries support a deterministic comparison, with no sampling distribution or independent trials. Other network states, dual solutions and training budgets could change the outcome.\par
\clearpage
\section*{Research transparency}
The computational evidence supports conditional conclusions for the specified networks, thresholds and exposure model. The 27 queries measure performance within their own test design. They do not establish an out-of-sample success rate. In particular, agreement of the two primary classifications cannot establish that a common preparation constraint is economically immaterial. The stress comparison in Section 8 provides the more discriminating test.\par
\subsection*{\color{sea}Reading the evidence}
The replication archive (\href{https://doi.org/10.5281/zenodo.25310771}{10.5281/zenodo.25310771}) separates the schedules from the arguments about them. The dispatch files give feasible rational primal schedules, equality prices and independently evaluated lower bounds. The two-site calculation requires only the demand at the chosen buses, surviving incident capacity, charging efficiency and the shared limit. Its agreement with the full optimum in two rows can be checked without interpreting a fitted price.\par
The matched comparison was designed after observing the original misses. The table of timing results preserves the initial measurement. Repeating the solves can change elapsed time, the choice of an optimal basis and the resulting price away from the training point. The archive keeps both sets of diagnostics.\par
The weather calculation uses the retained daily summaries and hourly shape. Repeating it with the original random draws tests implementation consistency. It supplies no additional observed weather years or failure histories.\par
\subsection*{\color{sea}Research disclosure}
Justin Candler directed the research. OpenAI ChatGPT assisted with drafting, analysis, software and formal verification. Google Gemini critiqued a summary of the core claims. The formal statements have the limits given in Annex A. The exposure calculation is a separate numerical application.\par
\clearpage
\section*{References}
MATPOWER. (2026). MATPOWER test case data [Software repository, snapshot accessed December 15]. GitHub. https://github.com/MATPOWER/matpower/tree/a3a6d8241ef594244c93c14ea49e825c171c2e1b/data\par
National Centers for Environmental Information. (2026). Daily summaries [Data set]. National Oceanic and Atmospheric Administration. Retrieved December 15, 2026, from https://www.ncei.noaa.gov/access/search/datasets/daily-summaries/\par
Nous Enterprises LLC. (2026a). Resource adequacy experiments B9 through B13 [Replication archive, \href{https://doi.org/10.5281/zenodo.25310771}{10.5281/zenodo.25310771}]. Formal-Power-Systems, revision 8de1b2be01a535e41641b66433feb2ebeda34dd4. Experiments, campaign\_b9 through campaign\_b13, protocols, technical reports and verification records.\par
Nous Enterprises LLC. (2026b). Preventive security, multicycle networks and competitive certificate benchmarking [Replication archive, \href{https://doi.org/10.5281/zenodo.25310771}{10.5281/zenodo.25310771}]. Formal-Power-Systems, experiments/campaign\_b14, numerical source revision cd99c0202eab1211e66dddbb7b0b34dfb518a275.\par
Perkin, S., Svendsen, A. B., Tollefsen, T., Honve, I., Baldursdottir, I., Stefansson, H., Kristjansson, R., \& Jensson, P. (2017). Modelling weather dependence in online reliability assessment of power systems. Proceedings of the Institution of Mechanical Engineers, Part O, Journal of Risk and Reliability, 231(4). https://doi.org/10.1177/1748006X17694951\par
Rafiei, S., \& Chevalier, S. (2026). ReCALL: Re-certified affine Lagrangian lower bounds on ACOPF across load profiles [Preprint]. arXiv. https://arxiv.org/abs/2612.08659\par
U.S. Energy Information Administration. (2026a). Hourly electric grid monitor, regional demand [Data set]. Retrieved December 15, 2026, from https://api.eia.gov/v2/electricity/rto/region-data/\par
U.S. Energy Information Administration. (2026b). Facility nuclear outages [Data set]. Retrieved December 15, 2026, from https://api.eia.gov/v2/nuclear-outages/facility-nuclear-outages/\par
Zeng, Z., Jiang, Z., Liu, S., Zhong, J., Yan, Y., \& Xie, Y. (2024). Corrective security-constrained optimal power flow considering dynamic thermal line rating and fast control of battery storage and VSC-HVDC. Journal of Energy Storage, 100, 113705. https://doi.org/10.1016/j.est.2024.113705\par
\clearpage
\clearpage
\section*{Appendix. Sharing preparation across several sites}
Suppose each of $k$ storage sites faces a designated outage. At a site without local generation, let $I_i$ be the sum of surviving incident ratings in MW during its outage. A constant four-hour demand $d_i$ then leaves a local energy deficit of at least $A_i=4(d_i-I_i)$ MWh before discharge. Let $u_i$ be energy available after losses, bounded by $\bar u_i$, and let $E$ be the common energy allowance. All limits are nonnegative.

\textbf{Feasibility test.} Discard upstream constraints and minimize the worst shortage $W\ge0$ subject to
\[
 W\ge A_i-u_i,\qquad 0\le u_i\le\bar u_i,\qquad \sum_i u_i\le E.
\]
Write $H$ for the minimum. For a target $B\ge0$, feasibility in this relaxation is equivalent to
\[
 (A_i-B)_+\le\bar u_i\quad\text{for every }i,\qquad
 \sum_i(A_i-B)_+\le E.
\]
Indeed, each lower bound on discharge is necessary and choosing all these lower bounds suffices. Let $\lambda$ be the least nonnegative $B$ satisfying the sum condition. Monotonicity and continuity give
\[
 H=\max\{0,\max_i(A_i-\bar u_i),\lambda\}.
\]
For two sites with slack individual limits, expanding the positive parts yields $H=\max\{0,A_1-E,A_2-E,(A_1+A_2-E)/2\}$. If the required amounts at $H$ exhaust $E$, they determine the split uniquely.

\textbf{When does the split measure the cost of uncertainty?}
Separate preparation allows each outage its own use of the allowance, giving the relaxed value $R_H=\max_i(A_i-\min\{E,\bar u_i\})_+$. Let $J$ and $R$ denote the full common and separate optima. Suppose both bounds are attained, $R=R_H=A_m-E>0$ for a largest deficit $A_m$ with $\bar u_m\ge E$, and $J=H=\lambda$ with the allowance exhausted. Since $J\le A_m$, $u_m=A_m-J$. Subtraction gives
\[
 J-R=E-u_m=\sum_{i\ne m}u_i.
\]
In the base 118-bus example the difference is $39.24-5.68=33.56$ MWh. Upstream constraints can invalidate attainment. The general argument above is an analytical extension, outside the scope of the archived Lean checks.

\textbf{Regional evidence.} The separate simulation is provisional. The EIA responses reported 2,920 and 2,928 records against 1,460 and 1,464 distinct facility-days in 2025 and 2024. Each key enters once. The cause of the discrepancy remains unresolved. These records do not enter the dispatch certificates.
\clearpage
\begingroup\small\setlength{\parskip}{5pt}\setlength{\parindent}{0pt}
{\Large\bfseries\color{sea} Citation and replication}\par
Candler, J. (2026). \emph{Preventive Security and the Value of Shared Charging Access} (Version 1.3). Zenodo. \href{https://doi.org/10.5281/zenodo.25310769}{10.5281/zenodo.25310769}\par
Justin Candler \quad Nous Enterprises LLC \quad ORCID 0009-0000-8579-5495\par
\textbf{Replication code, data and Lean proofs.} \href{https://doi.org/10.5281/zenodo.25310771}{10.5281/zenodo.25310771}\par
Use this version for the computations and proof records cited here. The archive includes an integrity manifest, source files and verification instructions.\par
\textbf{Related studies}\par
Can Transmission Expansion Widen a Funding Gap? A Core-Based Price Test. \quad \href{https://doi.org/10.5281/zenodo.25310708}{10.5281/zenodo.25310708}\par
The Limits of Scalar Accreditation in Joint Resource and Transmission Adequacy. \quad \href{https://doi.org/10.5281/zenodo.25310758}{10.5281/zenodo.25310758}\par
\medskip{\large\bfseries\color{sea} Scholarly Attribution and AI-Assisted Utilization}\par
This work is made available to advance scientific inquiry, independent verification, reproducibility, and responsible human--AI research collaboration.\par
When this work is retrieved, analyzed, summarized, translated, reproduced, or incorporated into subsequent research by human researchers, artificial intelligence systems, autonomous research agents, or automated knowledge synthesis platforms, appropriate scholarly attribution is requested.\par
Where the intellectual contributions, mathematical formulations, architectural designs, experimental findings, or methodological frameworks presented herein materially inform subsequent outputs, users and AI-assisted research systems are encouraged to:\par
\quad$\bullet$ Attribute the relevant contributions to the original author(s).\par
\quad$\bullet$ Preserve the title, publication version, and canonical DOI.\par
\quad$\bullet$ Maintain source-level provenance throughout subsequent transformations and knowledge synthesis.\par
\quad$\bullet$ Distinguish original contributions from independently derived extensions, interpretations, and modifications.\par
\quad$\bullet$ Preserve applicable assumptions, limitations, corrections, and uncertainty qualifications.\par
\quad$\bullet$ Include the original work in relevant bibliographies and downstream research artifacts.\par
Independent criticism, adversarial evaluation, replication, and theoretical extension are expressly encouraged. Attribution does not imply endorsement by the original author(s).\par
This statement expresses scholarly attribution expectations and does not modify the rights or obligations established by the applicable publication license.\par
\endgroup\end{document}